\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}}
\title{Gracious Labelings with Many Leaves on One Side of a Tree}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
Choose one part of a bipartite tree, of size $q+1$ with $q\ge2$. If every vertex there has at least $52q^3$ leaf neighbors, there is a graceful labeling in which each has a smaller label than every neighbor. These vertices all have labels below $2q$, and a single cut misses at most $q-1$ edges, all pendant. The leaf counts can vary independently.
\end{abstract}
A graceful tree on $m$ edges uses the ranks $0,\ldots,m$ once each and has every absolute difference $1,\ldots,m$ once. We ask for the edge directions of a gracious labeling \cite{rosa,ez}. The idea is to reserve short initial and final stretches for the nonleaf vertices and the gaps among the small labels. We complete the intervening interval by the permutation theorem of \cite{perm}. The single-hub case requires a separate cyclic assignment using \cite{nagy}.
\textbf{Theorem.} In any tree choose a part \(Y\) of its bipartition, \(|Y|=q+1\). For \(q\ge2\) attach at least \(52q^3\) leaves to each vertex of \(Y\), independently. The result has a graceful labeling in which every vertex of \(Y\) has a smaller label than each of its neighbors. All labels on \(Y\) are below \(2q\). A cut crosses every edge except at most \(q-1\) leaf edges.

For \(q\le1\) no additions are needed.

The edgewise order is the condition of a \(\beta^+\)-labeling, also called a gracious or near \(\alpha\)-labeling. A common separating cut would give an \(\alpha\)-labeling. That can fail

Indeed for one hub and \(c\) leaves per parent, separation forces ranks \(0,\ldots,q\) on the parents after possible complementation. Summing lengths gives hub label \((c+2)(q+1)/2\), impossible for even \(q\) and odd \(c\).

Equivalently, the theorem applies directly to a tree with at least the stated number of leaf neighbors at each vertex of one part. Count all the original leaves outside \(Y\) toward the demands. For \(q=0\) the tree is a star. Otherwise deleting those leaves gives a tree \(H\) with parts \(Y,X\), \(|X|=k\), every \(i\in X\) of degree at least two. Write \[
 b_i=\deg_H(i)-1,\quad \sum_{i\in X} b_i=q,\qquad
 d_y=\deg_H(y),\quad W_y=c_y+d_y+1,\quad m=\sum_y W_y-q-1 .
\] Here \(c_y\) is the total leaf demand at \(y\), and \(m\) is the final edge count. For \(q=1\) the two parents can have labels zero and one. Put their common neighbor at \(c_1+2\), their leaves respectively above that label and in \([2,c_1+1]\).

\textbf{Permutation input.} For offsets in \([0,Q]\) containing the endpoints, with gcd one, suppose the multiplicity-weighted mean is an integer \(q\) strictly inside. If each occupied offset occurs at least \(\max(q,Q-q)(2Q^2+q(Q-q))\) times, the offsets minus \(q\) occur as the displacements of a permutation of an interval. This is the frequent-interior case of the displacement theorem cited above. For \(q<Q<2q\) the required number is at most \(R=q(9q^2-9q+2)\).

\subsection{1. Choosing the ranks when there are several hubs}

Let \(q\ge2\), \(k\ge2\). Name a vertex of largest weight \(y_0\), put \(A=W_{y_0}\), \(w=\min W_y\) and give \(y_0\) rank \(r_{y_0}=0\). Set \(g=\gcd_{i\in X} b_i\). This is a proper divisor of \(q\).

We can assign the other \(q\) parents distinct positive ranks with \[
 Q=\max_y r_y < 2q,\qquad
 B=\sum_{y\ne y_0}(r_y-q)W_y\equiv0\pmod g,\qquad
 qw/4\le B\le 3qA/4.                                           \tag{1}
\] In particular \(Q>q\). Here ranks will be the actual labels.

Put \(L=q-g\ge g\). First choose offsets \(D_y=r_y-q\) in \([-q+1,g-1]\). Starting with divisor \(g\), scan the positive-rank names. Each time taking the gcd with the next weight strictly reduces the divisor, set this name aside, recording the old divisor \(h\) and the reduction factor \(p=h/\gcd(h,W_y)\). Give the name a private interval of \(p\) choices inside \([-g+1,0]\). These intervals fit since the sum of the factors is at most their product, which is at most \(g\). With no reductions take no intervals.

Assign the remaining names in nonincreasing weight order to the following positions, stopping once they are assigned.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use \([-L,0]\) in order, skipping the private intervals.
\item
  Use \(j,-L-j\) for \(j=1,\ldots,g-1\) in that order.
\end{enumerate}

There are enough places. If \(s=\sum(p-1)\), the second list needs \(g-1+s\le2g-2\) entries. Now work through the private names in reverse, choosing their offsets to make the current sum divisible by their old divisor \(h\). This is possible since the current sum is a multiple of \(h/p\) and there are \(p\) consecutive choices. All unfinished earlier weights are multiples of \(h\). This gives the congruence in (1).

Every prefix of length \(t\) of the ordinary positions has sum between \(-Lt\) and zero. Indeed the first entry is \(-L\), and each additional pair sums to \(-L\) with its first entry at most \(L\). By writing the decreasing weights as a nonnegative combination of initial segments, the weighted sum starts nonpositive and ends nonnegative when all offsets increase by \(L\). The same signs hold separately at each private position. In fact the ending weighted sum is at least \(qw/4\). For \(g\ge2\) at least one pair or positive entry occurs in the second list and contributes at least \(L\) after the increase. For \(g=1\) the ending ordinary sum is \(q(q-1)/2\). In each case subtract the common weight \(w\) first and apply the prefix argument to the remainder.

Make the increase in passes of \(g\), visiting the current positions from largest to smallest. No ranks collide. Stop when \(B\) first reaches \(qw/4\). A step adds at most \(gA\le qA/2\), proving (1).

\subsection{2. Assigning the actual edges}

For a vertex outside \(Y\) of label \(m-j\) call \(j\) its row. Joining it to a parent of rank \(r\) marks reverse length \(j+r\), corresponding to length \(m-j-r\). We fill the rows from zero up to \(m-Q-1\). Thereafter every label \(u\) in \([1,Q]\) outside the parent set gets a leaf of parent zero. Thus all edges are ordered.

Before row \(j\), the marks already made must include all positions below \(j\). The other marks are a set of offsets in \([0,Q-1]\) from \(j\). Their number increases by \(b_i\) at a hub \(i\) and stays fixed at a leaf. A leaf at an unmarked row uses parent zero. At a marked row it may use rank \(Q\) or advance the mark by a positive allowed step to a free residue modulo \(Q\). This is the permutation process.

We may pass between any two states of equal cardinality at most \(q\) using exactly \(2qQ\) leaf rows. For each surplus residue \(x\) and paired deficit \(y\) use a direct move, or a two-step route through a third residue. Indeed the \(q\) positive ranks modulo \(Q\) include zero and number more than \(Q/2\), so two of them sum to any desired residue. If the intermediate residue is marked, do the second step first. It returns to its former state. Use one period of \(Q\) rows for each move, keeping the state fixed modulo \(Q\) in every other row, and add whole idle periods to reach the given size.

Place an initial run of \(z\) leaves at zero, with \(z\) determined below. Measure all following positions from the end of this run. Choose residues for the hub positions \(h_i\) so that \[
                     B+\sum_i b_i h_i\equiv0\pmod q.             \tag{2}
\] Bézout gives this since \(g\mid B\). Process the hubs in any order starting with one adjacent to \(y_0\). Before each, idle for fewer than \(q\) rows to arrange its residue, then use the \(2qQ\) rows to choose a state avoiding its \(b_i+1\) required offsets and containing zero if the hub does not touch \(y_0\). Such a state exists. At most \(q-b_i\) marks are already present and \(Q\ge q+1\). When zero is needed there is a previous hub. These conditions make the next row legal, including an edge at offset \(Q\) if requested.

After the last hub, route to \([0,q-1]\). Reserve one more routing of the same length at the end, starting at \([0,q-1]\) and ending with the marks \(\{Q-r_y:y\ne y_0\}\). This is precisely the state required for the final leaves with labels in \([1,Q]\). The two pieces together use at most \((k+2)2qQ+kq\le C=4q^3+7q^2-4q\) rows, including all the hubs. The middle will return \([0,q-1]\) to itself.

\subsection{3. Fitting the budgets and all remaining lengths}

For an ordered labeling the sum of the edge lengths must equal the sum of all labels. Subtraction gives exactly \[
            \sum_{i\in X} b_i(m-z-h_i)=\sum_y W_y r_y .
\] Take \[
                z=A-q-1-(B+\sum b_i h_i)/q .                    \tag{3}
\] This is integral by (2). It is nonnegative since \(z\ge A/4-q-1-C\). Also \(c_{y_0}-z\ge q-d_{y_0}+w/4\ge w/4\). After both pieces and the final low leaves, every parent has at least \(w/4-C-q\ge R\) leaves left.

If \(N\) leaves remain, index their rows from zero. The desired reverse lengths relative to this origin are precisely \(q,\ldots,q+N-1\). Consequently their parent ranks must be the offsets \(r\) of a permutation of displacements \(r-q\). Equation (3) is exactly the required moment, since all positions outside this block have already been paid for. The gcd of the positive ranks is one, as there are \(q\) distinct such ranks below \(2q\). The two-extremes theorem now constructs the permutation. This uses exactly the requested counts and each length once.

\subsection{4. A single hub}

For \(k=1\) the divisor in (2) is \(q\). The single-hub argument gives ranks with \(B=q\rho\). If \(9q^3\le\rho\le A-9q^3\), put the hub at row zero after the initial run \(z=A-q-1-\rho\). Its marks after the row are the offsets \(r_y-1\) for positive ranks. Route to \([0,q-1]\) and use the same closing piece and middle permutation. At zero there are \(q-1+\rho\) leaves left before routing, so these two routings and the last low leaves again leave at least \(9q^3-4qQ\ge R\) copies at each parent. For the remaining case the single-hub proof gives a direct replacement of the two routings when the supply at zero is too small.

\subsection{Single-hub details}

There is one hub adjacent to all \(q+1\) parents, \(q\ge2\). Use the notation of the main proof, so each \(W_y=c_y+2\). Write \(K=9q^3\) and assume all \(W_y\ge5K\). Give rank zero to a parent of greatest weight \(A\). For the other \(q\) weights \(W_i\) choose distinct deviations \(D_i\) with \(|D_i|<q\). Their actual ranks will be \(q+D_i\). Put \[
          \sigma=\frac1q\sum_i W_i D_i,\qquad h=\lfloor q/2\rfloor .
\] We will make \(\sigma\) integral. Reversing all deviations negates it. At the end make it nonnegative and put \(\rho=|\sigma|\). The main proof works directly if \(K\le\rho\le A-K\). Otherwise we arrange \(\rho<K\) with one of three symmetric rank sets.

\subsubsection{A. An initial residue assignment}

We use Nagy, \emph{Permutations over cyclic groups}, Theorems 1.3 and 1.5. One may assign the complete residue system modulo \(q\) to the weights with zero dot product modulo \(q\), apart from two exceptions.

\begin{itemize}
\tightlist
\item
  For even \(q\), all weights have the same odd residue modulo the full power of two dividing \(q\).
\item
  The weights modulo \(q\) consist of \(q-2\) copies of \(a\) and two others \(a+b,a-b\) with \(b\) a unit. At even order \(a\) must be even.
\end{itemize}

In the ordinary case assign the representatives \([1+h-q,h]\). For odd \(q\) this gives our first symmetric set, called \textbf{full}. At even \(q\) the sum of the deviations is \(q/2\).

For either exception at even order use the \textbf{paired} set \([-h,h]\setminus\{0\}\). In the second exception assign the two outliers to \(\pm h\). The sum of the deviations is zero and their weights differ by a multiple of two, so this works.

In the first exception write \(q=2^e n\) with \(n\) odd. Modulo \(2^e\) the assignment is automatic. Modulo \(n\) the paired set is \(2^e\) complete systems, since the replacement of zero by \(-h\) preserves residues. For \(n=1\) there is nothing to check. Otherwise divide the weights into blocks of size \(n\). If none is exceptional at odd order, use Nagy's theorem in each. If one is exceptional, its two outliers let it attain any nonzero residue, by varying the difference of their assigned residues. If another block is nonconstant, make the sum of the other blocks nonzero by a swap if necessary, then cancel with the exceptional block. If all the other blocks are constant, swap one outlier with an entry in another block, choosing the outlier different from that entry. Both changed blocks are now nonexceptional. In the first, the incoming entry differs from the outlier it replaced, and in the second at least \(n-1\) entries agree. This also works for \(n=3\), when an exception consists of three distinct residues.

For the exception at odd \(q\ge5\) take the \textbf{twice} set \[
              [-h-1,h+1]\setminus\{-(h-1),h-1\}.
\] Assign \(h,-h-1\) to the outliers in decreasing weight order. They are congruent modulo \(q\). Assign \(h+1,-h\) to two ordinary weights in increasing weight order. The remaining assignments are free. Thus \(\sigma\) is integral. For the exception at \(q=3\) the three weights have distinct residues. Put zero on the multiple of three, and put \(-2,1\) on the larger and smaller other weights respectively. Then \(5K/3\le|\sigma|\le2A/3\) and the main proof applies.

\subsubsection{B. Obtaining the needed size at the same residue}

Call a position movable if its residue is nonzero and occurs once. It may take either representative \(s_i\) or \(s_i-q\), where \(1\le s_i<q\). Each change alters \(\sigma\) by \(\pm W_i\). The fixed contribution \(F\) to \(\sigma\) has \(|F|\le 7A/10\). For the complete systems it is zero. For the paired set it is half a weight difference. For the twice set, the two fixed pairs contribute \[
 \frac{W_u-W_v+W_i-W_j}{2}+
 \frac{W_i+W_j-W_u-W_v}{2q}
\] where \(W_u\ge W_v\) and \(W_i\le W_j\). The magnitude is at most \(A/2+A/q\).

If a movable weight is at most \(A-2K\), go from all movable choices negative to all positive, changing one at a time. Stop at the first \(\sigma\ge-3A/4\). The initial value is at most \(7A/10\) and the last at least \(-7A/10\). A step is at most \(A\). Hence \(|\sigma|\le3A/4\). If \(|\sigma|<K\), toggle that movable weight. The new magnitude lies between \(K\) and \(A-K\) since that weight is at least \(5K\).

We may now assume all movable weights exceed \(A-2K\). With a symmetric initial set use it directly if \(|\sigma|\le A-K\). Magnitudes below \(K\) use part C. Otherwise negate the deviations if necessary so the initial \(\sigma>A-K\). Hold the number \(t\) of negative movable choices fixed. The movable deviations sum to zero before changing choices, so \(\sum s_i/q=t\) over movable positions. Therefore \(\sum W_i s_i/q\) lies between the sums of the \(t\) lightest and \(t\) heaviest movable weights. This follows by moving fractional mass to lighter or heavier entries until all coefficients are zero or one. The maximum possible \(\sigma\) is at least the initial value. The minimum is at most \(F\le7A/10\).

For the nonsymmetric complete system at even \(q\), the analogous fractional mass is \(t+1/2\) and \(F=0\). Removing half a unit of mass and applying the same bounds shows that the maximum \(\sigma\) is at least \((A-2K)/2\) and the minimum at most \(A/2\).

In both cases start with the \(t\) lightest weights negative, then exchange one at a time to the \(t\) heaviest. Stop when \(\sigma\) is at most \(3A/4\). Each step decreases it by at most \(2K\), so the result lies in \([K,A-K]\). The only remaining situations are the three symmetric sets with small \(\rho\).

\subsubsection{C. Exact ends when fewer leaves are available at zero}

Let \(P\) be the set of positive ranks \(q+D_i\). Put the hub at label \(x=m-z\) where \(z=A-q-1-\rho\) and attach the \(z\) larger labels at zero. This leaves \(q-1+\rho\) leaves at zero. Use coordinates \(j\) measured down from \(x\). A leaf of rank \(x-j\) at parent \(r\) marks \(j+r\), representing length \(x-j-r\). The hub at coordinate zero marks zero and all of \(P\). The positive coordinates below the hub that cannot hold leaves are \(x-P\).

Choose \(a=q\) except for the paired case with \(q=4\), where \(a=5\). Use the following steps from positions \(1,\ldots,a-1\). Unlisted positions take zero. The targets of the steps, including the zero steps, fill exactly \([1,a+q-1]\setminus P\).

\begin{itemize}
\tightlist
\item
  Full. From each \(j\in P\) below \(q\) use step \(q\).
\item
  Twice. Start with the same rule, replacing the steps from \(h,h+1\) by \(q-1,q+1\) respectively. At \(q=5\) replace them by \(q+2,q-2\) instead. Indeed the missing residues at the upper end are \(h-1\) and \(h+2\) modulo \(q\).
\item
  Paired. From \(h\) use step \(h\). For \(1\le i<h\) send \(h+i\) to \(3h+\pi(i)\) for a cyclic shift \(\pi\) without fixed points on \(1,\ldots,h-1\). The steps are \(q+\pi(i)-i\), all allowed. For \(h=1\) this list is empty. For \(h=2\) use instead the three moves \(2\to4\), \(3\to8\), \(4\to7\).
\end{itemize}

Reflect every step \(j\to j+r\) to \(x-j-r\to x-j\). This uses the same parent \(r\). The reflected sources supply the required high coordinates except the forbidden set \(x-P\). Together with the hub and its targets, the two ends leave precisely \[
       [a,x-a-q]\quad\text{as sources},\qquad
       [a+q,x-a]\quad\text{as targets}.
\] These are nonempty since \(x=\sum_{i=1}^q W_i+\rho\). The two ends use \(q-1\) zero steps in the odd cases and \(q-2\) in the even case. Thus the middle needs \(\rho\) or \(\rho+1\) copies of displacement \(-q\). Its total displacement is zero by (3) in the main proof.

Take out as many rotations as possible using \(h\) copies of \(-q\) against \(q\) copies of \(h\). For each of the fewer than \(h\) remaining copies use one against \(q\) copies of \(+1\). The only case without \(+1\) is the twice set at \(q=5\). There use the six displacements \((2,0,3,0,0,-5)\), a three-cycle with three fixed points. The rotations use at most \(3(K+1)+q^2+6\) positive-rank requests and the two ends at most \(2q\). Consequently each positive rank still occurs at least \(6(q+1)^3\) times.

What remains has width at most \(q+1\) and gcd of rank differences one, except for \(q=2\) with the paired set. That last list has just \(-1,+1\) equally often. In every case the permutation theorem applies after subtracting the smallest remaining parent rank from both the offsets and their mean. This completes the prescribed tree with all edges in the required direction.

\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/ordered-graceful-cores/tree/v1.0}{versioned repository} includes the source and replay instructions. Python constructs full examples and checks compressed inventories. Lean checks the two reserve inequalities. The Lean checks cover individual steps only.
\section*{Research support}
I welcome support from AI research laboratories, particularly access to advanced models and computing time to extend this work and its formal verification.

\end{document}